\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Linear endpoint bounds for powers of the complex Riesz transform},
  pdfauthor={Shan Chenxi},
  pdfsubject={Harmonic analysis}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\BMO}{\mathrm{BMO}}
\newcommand{\dd}{\,\mathrm{d}}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\supp}{supp}

\title{Linear endpoint bounds for powers\\of the complex Riesz transform}
\author{Shan Chenxi\\[2pt]\small City University of Hong Kong}
\date{\small Preprint draft}

\begin{document}
\maketitle

\begin{abstract}
Let \(R=R_2+iR_1\) be the complex Riesz transform on the plane. We prove
that the norm of \(R^k\) from \(H^1\) to \(L^1\) is bounded by an
absolute constant times \(|k|\), for every nonzero integer \(k\).
The dual \(L^\infty\)-to-\(\BMO\) bound removes the logarithmic loss
in a theorem of Carbonaro, Dragi\v{c}evi\'c, and Kova\v{c}, whose lower
bound shows that the order \(|k|\) is sharp. The main estimate is a
localized \(L^2\) bound on each intermediate annulus. It uses an
explicit formula for the gradient of the difference of two angular
phases.
\end{abstract}


\section{Introduction}

Identify \(\RR^2\) with \(\CC\), and use the normalization of
Carbonaro, Dragi\v{c}evi\'c, and Kova\v{c}~\cite{CDK}.
The complex Riesz transform \(R=R_2+iR_1\) is the Fourier multiplier
with symbol \(\overline{\xi}/|\xi|\) for \(\xi\ne0\).
Their Theorem~1.3 bounds the norm of \(R^k:L^\infty\to\BMO\)
from below by a constant times \(k\) and from above by a constant
times \(k\log(k+1)\), for \(k\ge1\). We prove the matching
upper bound. Here \(H^1\) is the real-variable Hardy space on
\(\RR^2\), regarded as a space of complex-valued functions, and
\(\BMO\) is taken modulo constants.

\begin{theorem}\label{thm:main}
There is an absolute constant \(C\) such that for every
\(k\in\ZZ\setminus\{0\}\),
\[
  \|R^k\|_{H^1\to L^1}\le C|k|,
  \qquad
  \|R^k\|_{L^\infty\to\BMO}\le C|k|.
\]
In both cases the bounds have the optimal order in \(|k|\):
the corresponding norm is also at least \(c|k|\) for an absolute
constant \(c>0\).
\end{theorem}

The kernel magnitude alone gives a contribution of order \(|k|\)
on each dyadic annulus around the support of an atom. Below the
scale \(|k|\), there may be order \(\log(|k|+1)\) such annuli.
The proof instead uses cancellation in the angular phase to bound
the contribution of an annulus of radius \(s\) by \(Cs\).
These bounds form a geometric sum. Above the scale \(|k|\), the
mean zero of the atom gives the required decay.

\section{The normalized annular operator}

Write \(n=|k|\), and let \(dA\) denote planar Lebesgue measure.
The multiplier for \(R^k\) has modulus one, so \(R^k\) is an
isometry on \(L^2\), with \(L^2\) adjoint \(R^{-k}\).
Its principal-value convolution kernel is
\begin{equation}\label{eq:kernel}
  K_k(w)=\frac{i^n n}{2\pi |w|^2}
          \left(\frac{w}{|w|}\right)^{-k},
  \qquad w\ne0
\end{equation}
\cite[Eq.~(1.2)]{CDK}.
For a compactly supported \(L^2\) function, the convolution agrees
almost everywhere off the support with the ordinary kernel integral.
Indeed the distribution kernel agrees there with the smooth function
in \eqref{eq:kernel}; testing at positive distance from the support
gives the integral by Fubini.

Let \(D=\{y:|y|\le1\}\) and let
\(\Omega=\{u:1/2<|u|<4\}\).
Fix a real \(\chi\in C_c^\infty(\Omega)\) with
\(\chi(u)=1\) when \(1\le |u|\le2\).
For \(s\ge8\), define \(T_{s,k}:L^2(D)\to L^2(\RR^2)\) by
\begin{equation}\label{eq:T}
 (T_{s,k}f)(u)
 =\chi(u)\int_D
     \frac{1}{|u-y/s|^2}
     \left(\frac{u-y/s}{|u-y/s|}\right)^{-k}
     f(y)\dd A(y)
\end{equation}
on \(\Omega\), and by zero elsewhere. The denominator on \(\Omega\)
is bounded away from zero uniformly in \(s\) and \(y\).

\begin{lemma}\label{lem:annulus}
There is a constant \(C\), independent of \(s\ge8\) and \(k\ne0\),
such that
\[
   \|T_{s,k}\|_{L^2(D)\to L^2(\RR^2)}
      \le C\min\{1,s/n\}.
\]
\end{lemma}

\begin{proof}
For \(y,z\in D\) put \(a=y/s\), \(b=z/s\). The kernel of
\(T_{s,k}^*T_{s,k}\) is
\begin{equation}\label{eq:normal}
 M(y,z)=\int_\Omega
       \frac{\chi(u)^2}{|u-a|^2\,|u-b|^2}\,
       e^{ik\Phi(u)}\dd A(u),
 \qquad
 \Phi(u)=\operatorname{Im}\operatorname{Log}\frac{u-a}{u-b}.
\end{equation}
The adjoint conjugates the angular factor involving \(y\),
which accounts for the sign of \(\Phi\) in this formula.
To define the logarithm, note that
\[
 \left|\frac{u-a}{u-b}-1\right|
      =\frac{|a-b|}{|u-b|}
      \le\frac{1/4}{3/8}=\frac23
      \qquad (u\in\Omega).
\]
Use the analytic logarithm on \(\{w:|w-1|<1\}\) with value zero
at \(1\). This makes \(\Phi\) smooth on \(\Omega\), and
\(e^{ik\Phi}\) is precisely the product of the conjugated \(y\)-factor
and the \(z\)-factor from \eqref{eq:T}.

Write \(A(u)=\chi(u)^2/(|u-a|^2\,|u-b|^2)\). In particular,
\(\|A\|_1\le C\), which gives \(|M(y,z)|\le C\) without
a restriction on \(y-z\). Suppose now that \(y\ne z\), and
set \(\rho=|a-b|\). Identify a planar vector with its complex
coordinate and write the gradient as \(\partial_{u_1}+i\partial_{u_2}\).
The Cauchy--Riemann equations give
\[
 \nabla\Phi(u)
 =\frac{i}{\overline u-\overline a}
   -\frac{i}{\overline u-\overline b}
 =\frac{i(\overline a-\overline b)}
        {(\overline u-\overline a)(\overline u-\overline b)}.
\]
The gradient does not vanish on \(\Omega\). The vector field used
for integration by parts has the simple form
\begin{equation}\label{eq:field}
 V(u)=\frac{\nabla\Phi(u)}{|\nabla\Phi(u)|^2}
      =\frac{1}{\overline{\nabla\Phi(u)}}
      =\frac{i(u-a)(u-b)}{a-b}.
\end{equation}
Thus \(V\) and its derivatives through order three are bounded
on \(\Omega\) by \(C/\rho\). The derivatives of \(A\) through
order three are uniformly bounded because both distances are at
least \(3/8\) on \(\Omega\). Also \(\supp A\) is compact in \(\Omega\).

For \(L F=\Div(VF)\) we have
\(V\cdot\nabla e^{ik\Phi}=ik e^{ik\Phi}\). Integrating by parts
three times in \eqref{eq:normal} gives
\[
 M(y,z)=\left(-\frac{1}{ik}\right)^{\!3}
         \int_\Omega e^{ik\Phi(u)}L^3A(u)\dd A(u).
\]
No boundary terms appear, since \(A\) and the iterates \(L^jA\)
are supported in \(\supp\chi\). In each term of \(L^3A\)
there are three factors drawn from \(V\) and its derivatives,
and one derivative of \(A\) of order at most three, where order
zero is allowed. Consequently \(\|L^3A\|_1\le C\rho^{-3}\).
Combining this with the bound by \(\|A\|_1\) yields, for all \(y,z\),
\begin{equation}\label{eq:decay}
  |M(y,z)|\le C\bigl(1+n|y-z|/s\bigr)^{-3}.
\end{equation}
For fixed \(y\), the integral of the right-hand side over \(z\in D\)
is bounded both by a constant and by \(C(s/n)^2\). For the second
bound, extend the integral to \(\RR^2\) and change variables to
\(w=n(z-y)/s\); the integral of \((1+|w|)^{-3}\) in two
dimensions is finite. The same estimates hold with \(y\) and
\(z\) interchanged. Schur's test now gives
\(\|T_{s,k}^*T_{s,k}\|\le C\min\{1,(s/n)^2\}\).
Taking square roots proves the lemma.
\end{proof}

\section{The atomic bound and duality}

A \((1,2)\)-atom \(f\) is supported in a disk \(B\), has
integral zero, and satisfies \(\|f\|_2\le |B|^{-1/2}\).
In particular \(\|f\|_1\le1\). The Fourier multiplier of \(R^k\)
is homogeneous of degree zero, so translation and dilation invariance
reduce the atomic estimate to \(B=D\).
More explicitly, if \(g(u)=r^2 f(x_0+ru)\) for
\(B=B(x_0,r)\), then \(g\) is an atom on \(D\) and
\(\|R^kf\|_1=\|R^kg\|_1\).

For an atom \(f\) on \(D\), and \(s\le|x|\le2s\) with \(s\ge8\),
setting \(x=su\) in \eqref{eq:kernel} gives
\[
 R^kf(su)=\frac{i^n n}{2\pi s^2}\,(T_{s,k}f)(u).
\]
The planar change of variables cancels the factor \(s^{-2}\)
in the \(L^1\) integral. By Cauchy--Schwarz on the fixed annulus,
Lemma~\ref{lem:annulus}, and \(\|f\|_2\le\pi^{-1/2}\), we obtain
\begin{equation}\label{eq:annulusL1}
 \int_{s\le |x|\le 2s}|R^kf(x)|\dd A(x)
     \le C n\|T_{s,k}f\|_2
     \le C\min\{n,s\}.
\end{equation}
On \(|x|\le8\), Cauchy--Schwarz and the \(L^2\) isometry
give a bound by \(8\).

Set \(s_j=8\cdot2^j\) for \(j\ge0\), and let \(J\) be the first
index with \(s_J\ge n\). If \(J>0\), then \(s_J<2n\) and
\eqref{eq:annulusL1} gives a bound by
\(C\sum_{j<J}s_j\le C s_J\) on \(8\le|x|\le s_J\).
If \(J=0\) there is no intermediate region.

On \(|x|\ge s_J\) we use the mean zero of \(f\).
Differentiating \eqref{eq:kernel} radially and tangentially gives
\[
  |\nabla K_k(w)|\le C n(n+1)|w|^{-3},\qquad w\ne0 .
\]
Here the derivative of \(|w|^{-2}\) costs a factor \(2/|w|\),
whereas that of the angular factor costs \(n/|w|\).
Since \(|y|\le1\), the segment from \(x\) to \(x-y\) stays
at distance at least \(|x|/2\) from the origin. Thus
\[
 |R^kf(x)|
 =\left|\int_D\bigl(K_k(x-y)-K_k(x)\bigr) f(y)\dd A(y)\right|
 \le C n(n+1)|x|^{-3}\|f\|_1 .
\]
The integral over \(|x|\ge s_J\) is at most
\(C n(n+1)/s_J\le C' n\), because \(s_J\ge n\ge1\).
We have proved \(\|R^kf\|_1\le C n\) for every \((1,2)\)-atom.

The \(L^2\) multiplier is linear on finite sums of these atoms.
The finite atomic extension theorem of Meda, Sj\"ogren, and
Vallarino~\cite[Theorem~3.1 and Corollary~3.4]{MSV} therefore gives
a unique bounded map \(H^1\to L^1\) with norm at most \(Cn\).
This map agrees with the \(L^2\) multiplier on \(H^1\cap L^2\).
To check this, approximate an element of \(H^1\cap L^2\) in \(H^1\)
by finite atomic sums. The sums and their images converge in \(L^1\).
In the adjoint pairing against any Schwartz function whose Fourier
transform has compact support away from zero, the adjoint multiplier
preserves the Schwartz class. Passing to the limit shows that the
Fourier transform of the difference between the extension and the
\(L^2\) multiplier is supported at zero. This Fourier transform is
locally integrable, being the difference of an \(L^\infty\) function
and an \(L^2\) function. It must be zero.

Use the \(L^2\) adjoint relation and Fefferman--Stein duality
\cite{FS} to define \(R^k:L^\infty\to\BMO\) by duality from
\(R^{-k}:H^1\to L^1\). On \(L^\infty\cap L^2\) this agrees
with the multiplier modulo constants: the two give the same
pairing against every \((1,2)\)-atom. This proves the upper
bounds in Theorem~\ref{thm:main}.

For \(k>0\), the \(L^\infty\)-to-\(\BMO\) lower bound is
\cite[Theorem~1.3]{CDK}. The reflection \(u\mapsto\overline u\)
interchanges \(R^k\) and \(R^{-k}\) and preserves the endpoint
norms, so the bound holds for negative \(k\) as well.
Duality transfers it to the \(H^1\)-to-\(L^1\) norm.
This completes the proof of Theorem~\ref{thm:main}.

\section*{Author contribution and formal verification}

I guided the research, suggested ways to approach the problem, and reviewed the full proof. I also proposed revisions to clarify the motivation behind the key constructions. Generative AI developed the core argument and assisted with drafting and formalization.
A separate AI-assisted review checked the argument and
reproduced the formal theorem. The two endpoint estimates,
including the matching lower bounds, were formalized in Lean~4.19.0
as \texttt{RieszEndpoint.}\allowbreak\texttt{riesz\_sharp\_endpoints}. All 54 source modules
were rebuilt from scratch; the theorem depends only on the standard
Lean axioms. The formal statement uses countable $(1,2)$-atomic
Hardy space and ordinary mean-oscillation BMO. The formal lower-bound
proof uses a direct two-disk atom, while the linear lower order was
already established by Carbonaro, Dragi\v{c}evi\'c, and
Kova\v{c}~\cite{CDK}. This draft has not been externally refereed.

\end{document}